\documentclass[11pt,a4paper]{article}
\usepackage[width=156mm,height=238mm,centering]{geometry}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{microtype}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{
  pdftitle={Independent-face cohomology and the Alon–Jaeger–Tarsi conjecture over F₇},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={Nonvanishing in truncated symmetric algebras and affine avoidance over prime fields}
}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}

\theoremstyle{remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\inE}{s_{\mathrm{in},E}}
\newcommand{\inG}{s_{\mathrm{in},G}}
\newcommand{\cost}{c}
\newcommand{\uncap}{c^{+}}
\newcommand{\spn}[1]{\langle #1\rangle}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\GL}{GL}
\numberwithin{equation}{section}
\title{Independent-face cohomology and the\\
Alon--Jaeger--Tarsi conjecture over $\F_7$}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{December 19, 2026; expanded December 25, 2026}

\begin{document}
\maketitle

\begin{abstract}
For every prime $p\ge7$, a product of nonzero linear forms over $\F_p$ is
nonzero modulo the $p$th powers if every subspace of dimension $r$
contains at most $2r$ factors, counted with multiplicity. For every
invertible matrix $M$ over such a field, including $\F_7$,
one can therefore avoid one prescribed value in each coordinate of
$x$ and $Mx$. We prove a projection bound at any chosen factor by resolving
the restrictions on independent sets. At the larger bound $2r+p-3$,
vanishing occurs exactly when the factors include all directions of
a plane. The same characterization holds over $\F_5$ with bound
$(5r+8)/3$. Under the original bound $2r$ and for $p\ge7$,
multiplication is injective through degree $p-4$. In degree $p-3$
its kernel has one basis element for each set of four
directions in a plane and each copy of the six edge forms of $K_4$. For affine
avoidance, precisely the concurrent copies contribute to the space
of vanishing polynomials of degree at most $p-3$.
\end{abstract}

\section{Introduction}

A vector is \emph{nowhere zero} if none of its coordinates is zero.
The Alon--Jaeger--Tarsi conjecture asks whether every invertible linear
map over a finite field of order at least four takes some nowhere-zero
vector to a nowhere-zero vector. The two sets of coordinates give two
bases of linear forms. We start with the product of the forms and
ask which of its monomials can survive cancellation.

Let $V$ be a finite-dimensional vector space over $\F_p$, with $p$ prime.
We regard its elements as linear forms on $V^*$. For a finite multiset
$E$ of nonzero elements of $V$, write
\[
 m=|E|,\qquad f_E(W)=|\{\ell\in E:\ell\in W\}|,\qquad
 P_E=\prod_{\ell\in E}\ell .
\]
We count labels, so repeated forms contribute separately. Call $E$
\emph{$2$-sparse} if $f_E(W)\le 2\dim W$ for every subspace $W\le V$.
We use the graded algebra
\[
 T(V)=\Sym(V)/(v^p:v\in V).
\]
For any basis $X_1,\ldots,X_n$ the defining ideal is
$(X_1^p,\ldots,X_n^p)$, since $(u+v)^p=u^p+v^p$ and $c^p=c$ for
$c\in\F_p$. Thus truncation at exponent $p$ in each variable is
basis-independent. We write $P_E$ also for the image of the product in
$T(V)$ and take the empty product to be $1$.

\begin{theorem}\label{thm:main}
Let $p\ge 7$ be prime. For every finite-dimensional $\F_p$-space $V$ and
every $2$-sparse multiset $E$ of nonzero forms in $V$, one has
$P_E\ne 0$ in $T(V)$.
\end{theorem}

\begin{corollary}[Affine Alon--Jaeger--Tarsi conjecture]\label{cor:matrix}
For every prime $p\ge 7$, every $n\ge 1$, every $M\in\GL_n(\F_p)$ and
every $a,b\in\F_p^n$, there exists $x\in\F_p^n$ such that both $x+a$
and $Mx+b$ are nowhere zero.
\end{corollary}

\begin{proof}
In fact, over any prime field, $P_E\ne0$ in $T(V)$ suffices to avoid
one arbitrary value for each label. For constants $c_\ell\in\F_p$,
reduce $\prod_{\ell\in E}(\ell+c_\ell)$ modulo $X_j^p-X_j$ in each
variable. Every reduction strictly lowers the total degree of the
monomial being reduced. The degree-$m$ part of the remainder therefore
consists exactly of the terms of $P_E$ surviving in $T(V)$. The
remainder is nonzero and has individual degrees less than $p$. By
successive univariate interpolation it cannot vanish on all of $V^*$.
The reductions preserve values there.

Take $V=(\F_p^n)^*$ and concatenate the coordinate forms and the rows
of $M$. Each basis contributes at most $\dim W$ labels to $W$. Apply
Theorem~\ref{thm:main} and use the entries of $a$ and $b$ as the
constants in the two parts of the list.
\end{proof}

\paragraph{Earlier work.}
Jaeger posed the case of order five at Eger in 1981, as recorded by
Alon and Tarsi~\cite[p.~393]{AT}. They formulated the general
conjecture and proved it over proper extension fields
\cite[Conjecture~1 and Theorem~1]{AT}. Prescribing forbidden values
is related to group connectivity~\cite{JLPT} and to the matrix
choosability problem of DeVos~\cite{DeVos}. Nagy and Pach~\cite{NP}
proved affine avoidance for primes $p>61$ other than $79$.
Their method uses the group algebra. In that algebra the linear
forms in Theorem~\ref{thm:main} are the initial terms of the
corresponding augmentation factors. Indeed, writing $g^v$ for the basis element indexed by $v$ and
$X_i=1-g^{e_i}$ for a basis $(e_i)$ of $V$, we have $X_i^p=0$
and $1-g^v\equiv\sum_i v_i X_i$ modulo terms of degree at least two.
The resulting map from $T(V)$ to the group algebra over $\F_p$ is
surjective and the dimensions agree. Thus Theorem~\ref{thm:main}
already gives nonvanishing in the lowest possible degree.

Peng and Wu~\cite{PW} obtained the homogeneous assertion for primes
$p\ge37$. Wu and Peng~\cite{WP} proved affine avoidance through
dimensions $11$ and $48$ over $\F_5$ and $\F_7$, respectively.
Oli Research~\cite[Theorem~3]{Oli} obtained $12$ and $54$ by a uniform
coefficient bound. Abdul-Hadi~\cite[Theorem~1.2]{AH} proved the affine
assertion for fields of order at least four except five and seven.

Independently and contemporaneously, Abdul-Hadi~\cite[Theorem~1.1]{AH7}
proved Corollary~\ref{cor:matrix} with two additional affine hyperplanes
by Fourier analysis, and Jafari~\cite[Theorem~A and Corollary~4.3]{J}
proved the stronger assertion that multiplication by $P_E$ is injective
through degree $p-4$ for $2$-sparse lists. Jafari's argument also uses
independent sets, a Koszul resolution and the cost $\min\{b+1,4\}$.
In both cohomological arguments the pivot can be prescribed.
We first extract a coefficient
at the chosen root and use the resulting cohomology class to find
a subspace containing that factor, with simultaneous bounds on its rank,
its directions and the multiplicities lost on projection. Abdul-Hadi
uses this form of the bound over $\F_5$ in~\cite[Section~2]{AH5}.
None of these matrix results is needed in the proofs below.

\paragraph{The boundary.}
A \emph{pencil} consists of one label in each of the $p+1$ directions
of a two-dimensional space. In coordinates its product is a nonzero
scalar multiple of
\begin{equation}\label{eq:pencil}
 y\prod_{t\in\F_p}(x-ty)=x^py-xy^p.
\end{equation}
This is zero in $T(V)$. We will show that under the bounds
\[
 f_E(W)\le
 \begin{cases}
  2\dim W+p-3 & (p\ge7),\\
  (5\dim W+8)/3 & (p=5),
 \end{cases}
\]
this is the only obstruction. For prescribed forbidden values it matters
whether the corresponding affine lines of the pencil are concurrent.
For $2$-sparse lists and $p\ge7$ we also ask about polynomial
multipliers in degree $p-3$. The missing factors of a pencil
through four given directions supply one example. The six edge
forms of a complete graph on four vertices give another.
These account for the entire kernel in that degree
(Theorems~\ref{thm:kernel} and~\ref{thm:basis}).

\paragraph{Proof outline.}
The leading coefficient after removing one direction is divisible by
several powers separately. Section~\ref{sec:cohomology} resolves these
conditions on independent sets. Divisibility sees only the largest
multiplicity in each projected direction, whereas projection of a
product adds the multiplicities. Section~\ref{sec:potential} compares
the two counts. Applying the comparison in every further quotient
allows us to recover the full multiplicities in
Section~\ref{sec:edge}. Section~\ref{sec:kernel} treats the first
degree beyond the uniform injectivity bound. In
Section~\ref{sec:evaluation} the two highest degrees of an affine
product distinguish the configurations that survive translation.
Corollary~\ref{cor:fields} treats extension fields, where a Fano
plane gives an additional obstruction in characteristic two.

\section{Products and projections}\label{sec:root}

For $W\le V$, write $E_{\mathrm{in}}$ for the labels in $W$ and
$G$ for the images in $V/W$ of all remaining labels. We call $G$ the
\emph{full projected list}, retaining every multiplicity.

\begin{lemma}[Lowest inside degree]\label{lem:split}
If $P_{E_{\mathrm{in}}}\ne0$ in $T(W)$ and $P_G\ne0$ in $T(V/W)$,
then $P_E\ne0$ in $T(V)$.
\end{lemma}

\begin{proof}
A splitting gives $T(V)\simeq T(W)\otimes T(V/W)$ by using adapted
coordinates. In particular $T(W)\to T(V)$ is injective. Each inside
label contributes one to the first degree. Taking the quotient component
of every outside label gives the entire component of first degree
$f_E(W)$, namely $P_{E_{\mathrm{in}}}\otimes P_G$. This tensor is
nonzero, and terms of larger first degree cannot cancel it.
\end{proof}

\subsection{Two counts for a projection}

A \emph{direction} is a one-dimensional subspace. Choose a representative
for each direction $D$ occurring in $E$ and let $b_D$ be its multiplicity.
Up to a nonzero scalar, its contribution to the product is the
$b_D$-th power of the representative. Call a list \emph{simple} if its
directions are distinct. For $U\le V$, write $\pi_U:V\to V/U$ for the
quotient map and put
\begin{align*}
 \inE(U)&=\#\{D:D\subseteq U\},\\
 B_E(U)&=\sum_{D'}\max_{\pi_U(D)=D'} b_D, & F_E(U)&=m-B_E(U).
\end{align*}
Here $D$ runs over occurring directions and $D'$ over their distinct
nonzero images. Thus $F_E(U)$ counts all inside labels and, in each
outside class, all labels except those of a heaviest original direction.
For fixed $U$, both $\inE(U)$ and $F_E(U)$ are nondecreasing under
addition of labels, since one new label increases $B_E(U)$ by at most one.

\begin{theorem}\label{thm:five}
Let $V$ be a finite-dimensional $\F_5$-space and $E$ a multiset of
nonzero forms in $V$. Each of the following hypotheses separately
implies $P_E\ne0$ in $T(V)$.
\begin{enumerate}
\item[\textup{(i)}] \textup{(Density)} $3f_E(W)<5\dim W+4$ for every
nonzero subspace $W\le V$.
\item[\textup{(ii)}] \textup{(Projection)} All direction weights are
at most four, and $F_E(W)\le2\dim W+2$ for every subspace $W\le V$.
\end{enumerate}
In either case, for any offsets $c_\ell\in\F_5$ there is $x\in V^*$
with $\ell(x)+c_\ell\ne0$ for every label $\ell\in E$.
\end{theorem}

For example, a pair of bases already fails (i) on the whole space
in dimension four. Theorem~\ref{thm:edge} will improve the constant
$4$ to $8$ and describe equality. The unrestricted matrix problem
over $\F_5$ is not settled here.

\subsection{A projection through a prescribed direction}

\begin{lemma}[Weighted root lemma]\label{lem:root}
Suppose $P_E=0$ in $T(V)$, every proper subproduct is nonzero, and
$b_D<p$ for every direction. For any representative $v$ of a direction
in $E$ there exist a subspace $U$ spanned by labels of $E$ and containing
$v$, and integers $q,h\ge0$, such that, with $a=\dim U$,
\begin{equation}\label{eq:root}
 \begin{gathered}
 h\le q,\qquad a\le 1+2q+h,\\
 \inE(U)\ge a+h,\qquad F_E(U)\ge p+pq+h.
 \end{gathered}
\end{equation}
\end{lemma}

\paragraph{Removing the root direction.}\label{subsec:root}

We begin the proof of Lemma~\ref{lem:root}. Let $b$ be the weight of
the chosen direction, $L=V/\spn{v}$ and $R$ the product after removing
all $b$ copies. In coordinates starting with $v$, minimality gives
$v^bR=0$ but $v^{b-1}R\ne0$. Thus the first nonzero coefficient of $R$
occurs at exponent $p-b$, giving
\begin{equation}\label{eq:coefficient}
 R=v^{p-b}Q+\sum_{j=p-b+1}^{p-1} v^j Q_j,\qquad
 0\ne Q\in T(L)_{m-p}.
\end{equation}
Here we have used a complement to lift coefficients. Changing a lift by
a multiple of $v$ changes a term only in higher $v$-degrees, so the
leading coefficient in $T(L)$ is independent of the complement.

For each other representative $u$, choose a complement containing $u$.
If $u$ has weight $b_u$, extracting the coefficient in this complement
shows that $Q\in(\bar u^{\,b_u})$ in $T(L)$. Only \emph{separate}
divisibility follows from these choices of complement. Among the
representatives with the same projected direction retain one of maximum
weight. Its condition implies all the others in that class. Write $A$
for the resulting weighted list in $L$.

\section{Independent-face cohomology}\label{sec:cohomology}

\subsection{The restriction complex}

Two distinct projected lines can meet in the next quotient. For example,
modulo $x$, both $y$ and $x+y$ give $y$. A coefficient divisible by
each image need only be divisible by $y$ once. We will keep the
individual restrictions, but impose simultaneous relations only on
sets that extend to coordinates.

For the construction allow any ordered list $A$ of nonzero vectors
$u_i\in L$ with weights $1\le b_i<p$. Different labels may now be
parallel, and $A$ need not span $L$. A face is a set $S$ of labels whose
vectors are independent. Write
\[
 W_S=\spn{u_i:i\in S},\qquad
 R_S=\Sym(L)/(u_i^{b_i}:i\in S).
\]
Define a cochain complex by
\begin{equation}\label{eq:complex}
 C^j_{d,k}(A;L)=
 \bigoplus_{\substack{S\text{ a face}\\ |S|=j}}
 (R_S)_d\otimes\bigwedge^k(L/W_S).
\end{equation}
The empty face is in degree zero. Negative indices give zero terms.
We write $S+i=S\cup\{i\}$. The differential $\delta$ adds one label
$i\notin S$ when $S+i$ is a face, using the natural quotient maps on
both factors with sign $(-1)^{|\{j\in S:j<i\}|}$. For each final face
both orders of adding two labels occur, with opposite signs. Thus
$\delta^2=0$. Reordering labels gives an isomorphic complex by the
induced changes of orientation on the faces.

Let $\overline C_D(A;L)$ use instead the coefficients
\[
 \bigl(T(L)/(u_i^{b_i}:i\in S)\bigr)_D
\]
with the same face signs. For $A$ from Section~\ref{subsec:root} and
$D=m-p$, the element $Q$ of \eqref{eq:coefficient} lies in the kernel
of all restrictions from the empty face. There are no boundaries in
degree zero, so $H^0(\overline C_D(A;L))\ne0$.

\subsection{A resolution and its diagonal}\label{subsec:diagonal}

We first remove the Frobenius truncation. On a face the powers of
the missing coordinates form a regular sequence. Each step of its
Koszul resolution costs $p$ in polynomial degree. The same step
raises the cohomological degree in which an obstruction can occur.

Set $D=m-p\ge0$ and $X_k=C_{D-pk,k}(A;L)$. The map
\[
 L/W_S\longrightarrow (R_S)_p,\qquad \bar w\longmapsto w^p
\]
is well defined since, for $z\in W_S$, the power $z^p$ is a linear combination
of the $u_i^p$ with $i\in S$, all zero in $R_S$. Additivity follows from
Frobenius, and $(cw)^p=c^p w^p=cw^p$ for $c\in\F_p$. In particular the
map is linear over the prime field. It defines the Koszul differential
$\partial:X_k\to X_{k-1}$ by
\[
 r\otimes(\bar w_1\wedge\cdots\wedge\bar w_k)
 \longmapsto \sum_{t=1}^k(-1)^{t-1}r w_t^p\otimes
 \bar w_1\wedge\cdots\wedge\widehat{\bar w_t}\wedge\cdots\wedge\bar w_k .
\]
It commutes with all restrictions and hence is a map of cochain
complexes.

Write $N=\min\{\dim L,\lfloor D/p\rfloor\}$. We claim that the
augmentation gives an exact sequence of complexes
\begin{equation}\label{eq:resolution}
 0\longrightarrow X_N\longrightarrow\cdots\longrightarrow X_1
 \longrightarrow X_0\longrightarrow\overline C_D(A;L)\longrightarrow0,
\end{equation}
where only the terms with $0\le k\le N$ are included. Indeed, on a
face $S$ extend its vectors to a basis of $L$. The variables from $S$
are truncated at $b_i$, and the complementary variables are free. Fix
the exponents of the former and, for each free variable, fix its
exponent plus $p$ times its indicator in the wedge. If any such total
is at least $p$, the corresponding factor of the tensor complex is a
two-term identity map, hence contractible. Otherwise only the unwedged
monomial occurs, and it survives in the augmentation. This proves
exactness face by face. Independence is essential for these coordinates.

For clarity, put $Z_0=\overline C_D(A;L)$ and, successively, let
$Z_{k+1}$ be the kernel of $X_k\to Z_k$. By \eqref{eq:resolution} we
have $Z_{N+1}=0$ and short exact sequences
\[
 0\longrightarrow Z_{k+1}\longrightarrow X_k\longrightarrow Z_k
 \longrightarrow0\qquad(0\le k\le N).
\]
The relevant part of each long exact sequence is
\[
 H^k(X_k)\longrightarrow H^k(Z_k)\longrightarrow H^{k+1}(Z_{k+1}).
\]
Starting at $H^0(Z_0)\ne0$, either the group on the left is nonzero or
the group on the right is nonzero and we continue. We obtain some
$0\le q\le N$ with
\begin{equation}\label{eq:diagonal}
 H^q\bigl(C_{m-p-pq,q}(A;L)\bigr)\ne0.
\end{equation}
We will also use the following consequence of exactness. If a complex
with a finite filtration by subcomplexes has nonzero $H^\ell$, then
some graded piece has nonzero $H^\ell$ because at each step the subcomplex
or the quotient must have nonzero cohomology in that same degree.

\subsection{Contraction of a fixed face}\label{subsec:contract}

Fix an independent $I$ and consider the subcomplex of
$C_{d,k}(A;L)$ on faces containing $I$. Its faces have the form
$I\cup S$, where $S$ is independent in the projected list $A/I$ in
$L/W_I$. Here and throughout a contraction, remove zero images and
retain all other labels with their existing weights. The cochain
degree is $|I|+|S|$, and ordering $I$ first gives the usual shift sign
$(-1)^{|I|}$ on the differential.

Filter each $R_{I\cup S}$ by decreasing powers of the ideal generated
by $W_I$. This filtration is finite in degree $d$ and preserved by all
restrictions. With $\bar u_i$ denoting the image in $L/W_I$, we have
\begin{equation}\label{eq:graded}
 \operatorname{gr}^{t}(R_{I\cup S})_d\simeq
 \left(\frac{\Sym(W_I)}{(u_i^{b_i}:i\in I)}\right)_{\!t}
 \otimes
 \left(\frac{\Sym(L/W_I)}{(\bar u_i^{\,b_i}:i\in S)}\right)_{\!d-t}.
\end{equation}
From right to left, multiply the first factor by any lift of the
second. Changing lifts introduces at least one further factor from
$W_I$, and the relations on the right hold by choosing the actual
$u_i$ for $i\in S$ as lifts. Extending $I\cup S$ to a basis shows on
monomials that the map is an isomorphism. Its independence of the lifts
makes it compatible with enlarging $S$ without any simultaneous choice
of complements for different faces.

The exterior factor already uses $(L/W_I)/\spn{\bar u_i:i\in S}$.
The first tensor factor in \eqref{eq:graded} is constant across the
faces. Hence nonzero $H^\ell$ of the subcomplex gives, for some $t\ge0$,
\begin{equation}\label{eq:contraction}
 H^{\ell-|I|}\bigl(C_{d-t,k}(A/I;L/W_I)\bigr)\ne0.
\end{equation}
In a variant we impose the relations for $I$ and quotient the exterior
space by $W_I$ from the outset, indexing the terms by $S$ in degree
$|S|$. The same proof then gives
\eqref{eq:contraction} with $\ell$ in place of $\ell-|I|$.

\subsection{Pivot alternatives}\label{subsec:pivot}

Suppose $H^\ell(C_{d,k}(A;L))\ne0$ and $A$ is nonempty.
A pivot can be removed by division, at the cost of its weight in $d$,
unless its exterior direction or a dependence prevents division.
In the latter cases we contract a subspace and pay in $k$ or $\ell$.

\paragraph{Parallel labels.}
If two labels are parallel, take the lighter one, say $i$, breaking
ties arbitrarily. The subcomplex on faces containing $i$ has quotient
the deletion complex on $A\setminus\{i\}$. Nonvanishing in the quotient
allows deletion at no cost, leaving a representative of at least the
same weight. Nonvanishing in the subcomplex instead contracts $i$ by
\eqref{eq:contraction}, decreasing $\ell$ by one. We always treat
parallel labels before choosing a pivot in a simple list.

\paragraph{A surjective restriction.}
Now let $A$ be simple. Put any chosen pivot $i$ first and let
$B=A\setminus\{i\}$. For the moment write $X_{d,k}=C_{d,k}(B;L)$.
Let $Y_{d,k}$ have in degree $j$ the terms
\[
 (R_{S+i})_d\otimes\bigwedge^k(L/W_{S+i}),\qquad
 |S|=j,\quad S\subseteq B,\quad S+i\text{ independent},
\]
with the signs for adding labels to $S$ in $B$. Give it zero terms
on the other faces. Restriction to $S+i$ gives a degreewise surjection
$r:X_{d,k}\to Y_{d,k}$. This is a cochain map since every enlargement
of a face spanning $u_i$ still spans $u_i$. Abbreviate $X=X_{d,k}$, $Y=Y_{d,k}$ and
let $K=\ker r$.

Separating the faces according to whether they contain $i$ gives
\[
 C^j_{d,k}(A;L)=X^j\oplus Y^{j-1},\qquad
 (x,y)\longmapsto(\delta x,rx-\delta y).
\]
The inclusion $x\mapsto(x,0)$ embeds $K$ in this complex. The quotient
is $Y^j\oplus Y^{j-1}$ with differential
$(u,v)\mapsto(\delta u,u-\delta v)$ and contracting homotopy
$(u,v)\mapsto(v,0)$. The long exact sequence therefore gives
\begin{equation}\label{eq:kernel}
 H^\ell(K)\simeq H^\ell(C_{d,k}(A;L))
\end{equation}
in the same degree, with no shift.

\paragraph{Faces spanning the pivot.}
Let $N_{d,k}\subseteq X_{d,k}$ be the subcomplex on faces $S$ with
$u_i\in W_S$. It lies in $K$, since the target on such faces is zero.
The expression of $u_i$ in the independent vectors of $S$ is unique.
Its support $I$ is the unique minimal subset of $S$ spanning $u_i$.
On every independent enlargement the old expression, extended by zero
coefficients, is still unique. Thus these faces are upward closed and
split as a disjoint union of the families of faces containing $I$, one
for each minimal support $I$. The differential preserves the families,
so $N_{d,k}$ is the direct sum of their subcomplexes. Every such $I$
has size $w\ge2$ by simplicity. If $H^\ell(N_{d,k})\ne0$, contract
one of these $I$ by \eqref{eq:contraction}. The contracted rank increases by $w$,
$\ell$ decreases by $w$, and the pivot also projects to zero.

\paragraph{Faces not spanning the pivot.}
Otherwise $H^\ell(K/N_{d,k})\ne0$ by \eqref{eq:kernel}. On the remaining
faces $S$, extending $S+i$ to a basis shows that $u_i$ is a free
polynomial variable in $R_S$. There is a short exact sequence
\begin{equation}\label{eq:nonspan}
 0\longrightarrow X_{d-b_i,k}/N_{d-b_i,k}
 \xrightarrow{\ \cdot u_i^{b_i}\ } K/N_{d,k}
 \longrightarrow Y_{d,k-1}\longrightarrow 0.
\end{equation}
Indeed multiplication is injective on these faces, and its image is
the kernel of restriction on the polynomial factor tensored with the
full exterior factor. Modulo this image the polynomial factor is
$(R_{S+i})_d$ and the exterior factor is the kernel of
\[
 \bigwedge^k(L/W_S)\longrightarrow\bigwedge^k(L/W_{S+i}).
\]
Wedging lifts with the image of $u_i$ identifies this kernel with
$\bigwedge^{k-1}(L/W_{S+i})$. This map is independent of the lifts
and is an isomorphism in a basis starting with that image.
It commutes with nonspanning enlargements. Maps to spanning faces have
been suppressed in all three terms of \eqref{eq:nonspan}.

Nonzero $H^\ell(Y_{d,k-1})$ contracts the pivot by the fixed-power
variant of Section~\ref{subsec:contract}. This decreases $k$ by one
and leaves $\ell$ unchanged. If instead the left term of
\eqref{eq:nonspan} has nonzero $H^\ell$, use the exact segment
\[
 H^\ell(X_{d-b_i,k})\longrightarrow
 H^\ell(X_{d-b_i,k}/N_{d-b_i,k})\longrightarrow
 H^{\ell+1}(N_{d-b_i,k}).
\]
The first possibility deletes the pivot at cost $b_i$ in $d$.
The last contracts a minimal support of size $w\ge2$ starting in
cochain degree $\ell+1$. This \emph{shifted contraction} decreases
$\ell$ by $w-1$ and costs at least $b_i$ in $d$. In particular, the
shift occurs on the polynomial side of \eqref{eq:nonspan}, not on the
exterior side.

\subsection{Accounting for the contractions}\label{subsec:accounting}

The last row of the table below is essential. For the three unit weights on $x,y,x+y$
in a plane, $C_{1,0}$ has dimensions $2,3,0$ and its first map is
injective, so $H^1$ has dimension one. Paid deletion leaves two
independent labels in polynomial degree zero, with zero $H^1$.
Only the shifted contraction of the pair spanning the pivot is
available (see also~\cite[Section~2]{J}).

The following table records the increase in contracted rank and the
decreases in the three indices. In a contraction $t\ge0$ is the
filtration degree in \eqref{eq:graded}.
\par\smallskip\noindent\begin{minipage}{\linewidth}\centering
\begin{tabular}{@{}lcccc@{}}
\toprule
Operation & Rank gain & Drop in $\ell$ & Drop in $k$ & Drop in $d$\\
\midrule
Free deletion       & $0$ & $0$   & $0$ & $0$ \\
Parallel contraction & $1$ & $1$   & $0$ & $t$ \\
Paid deletion       & $0$ & $0$   & $0$ & $b_i$ \\
Exterior contraction & $1$ & $0$   & $1$ & $t$ \\
Support contraction & $w$ & $w$   & $0$ & $t$ \\
Shifted contraction & $w$ & $w-1$ & $0$ & $b_i+t$ \\
\bottomrule
\end{tabular}
\end{minipage}\par\smallskip

\begin{proof}[Conclusion of the proof of Lemma~\ref{lem:root}]
Start from \eqref{eq:diagonal} with
$(\ell,k,d)=(q,q,m-p-pq)$. Each operation removes at least one label,
so iteration ends with the empty list. The indices stay nonnegative
because the chosen cohomology group stays nonzero. Starting with
$\spn{v}$, at each contraction take the preimage of the contracted
space in $V$. This gives a nested sequence ending at $U$, spanned by
original labels, of dimension $a$ equal to one plus the total rank gain.

Let $h$ count the shifted contractions. Each uses at least one unit
of $\ell$, so $h\le q$. The exterior contractions gain at most $q$
ranks in total. The other contractions gain at most $q+h$, since only
the shifted ones gain one more rank than the decrease in $\ell$. Thus
$a\le1+2q+h$. Every rank gain of $w$ uses $w$ distinct original
directions, nonzero modulo the space already contracted. At a shifted
contraction there is also the pivot, distinct from the support directions
by simplicity and absorbed with them. Counting the root as well, none
of these directions is counted twice, so $\inE(U)\ge a+h$.

Finally fix a nonzero direction in $V/U$ and follow a heaviest original
representative in that class. If it is discarded for free, including
at the initial simplification modulo $v$, follow the surviving parallel
representative instead. Its weight is at least as large and its final
class is the same. This representative cannot be absorbed at any step,
since its final image is nonzero. It must therefore end in a paid
deletion. Distinct final classes require distinct such deletions, costing
at least $B_E(U)$ in total. The $h$ shifted contractions cost at least
one each, separately from these deletions. Consequently
\[
 m-p-pq\ge B_E(U)+h,\qquad F_E(U)=m-B_E(U)\ge p+pq+h.
\]
This proves all of \eqref{eq:root}.
\end{proof}

\section{Bounds in successive quotients}\label{sec:potential}

\subsection{Allowing a multiplier}

For a nonnegative integer $d$, say that $E$ has a \emph{kernel through degree $d$} if
$gP_E=0$ in $T(V)$ for some nonzero homogeneous $g$ of degree
$e\le d$. Call $E$ \emph{minimal} for this property if no proper
sublist has such a kernel, even with another multiplier. The property
is unchanged on passing to the span of $E$, by taking a nonzero
coefficient in the complementary variables. We will use
\begin{equation}\label{eq:parameters}
 (\rho,\sigma)=
 \begin{cases}
 (4,p-3)&p\ge7,\\
 (10/3,8/3)&p=5,
 \end{cases}
 \qquad 0\le d\le\sigma,\qquad \gamma=\sigma-d .
\end{equation}
In both cases $\rho+\sigma=p+1$.

Let $E$ be minimal and span $V$. For \emph{every} proper $W<V$ the
full projected list, denoted by $E/W$, has a kernel through degree $d$.
Indeed, take the first nonzero component of $g$ in the $W$-degree,
say of bidegree $(i,e-i)$, in the splitting of Lemma~\ref{lem:split}.
The tensor product of multiplication by $P_{E_{\rm in}}$ and by
$P_{E/W}$ kills this component. The first map is injective by
minimality, so the second has a kernel in degree $e-i$.
This is the graded splitting argument of~\cite[Lemma~3.1]{J}.
The conclusion holds in all further nonzero quotients since full
projection is transitive.

If a direction has weight at least $p$, minimality forces $E$ to be
$p$ parallel labels, possible only for $d=0$. Otherwise the proof of
Lemma~\ref{lem:root} applies with $R$ replaced by $gR$. Indeed
$v^{b-1}gR\ne0$ by minimality, and every separate divisibility
condition still holds. The degree of $Q$ is now $m+e-p$, so the
initial polynomial degree in the table is $m+e-p-pq$.
Thus at every chosen root there is a subspace $U$ as in the lemma with
\begin{equation}\label{eq:multroot}
 h\le q,\quad a\le1+2q+h,\quad \inE(U)\ge a+h,\quad
 F_E(U)\ge p+pq+h-e .
\end{equation}
We will use the inequalities
\begin{align}
 F_E(U)&\ge 2a+p-2-d+(p-4)q-h,\label{eq:proj}\\
 F_E(U)+\inE(U)&\ge \rho a+\gamma .\label{eq:budget}
\end{align}
In fact the excess in \eqref{eq:budget} is at least
\begin{equation}\label{eq:slack}
 (d-e)+(\rho-1)(1+2q+h-a)+
 \begin{cases}
 (p-7)q+(q-h)&p\ge7,\\
 (q-h)/3&p=5.
 \end{cases}
\end{equation}
These estimates follow by substitution in \eqref{eq:multroot}.
In particular equality in \eqref{eq:budget} forces $e=d$, $h=q$,
$a=1+3q$ and $\inE(U)=a+h$. It also forces $q=0$ if $p>7$.

\subsection{Counting the full list}

Write $s(G)$ for the number of directions in a list $G$. We use two
sums over its directions of multiplicities $b_D$, given by
\[
 \cost(G)=\sum_D\min\{b_D+1,4\},\qquad
 \uncap(G)=\sum_D(b_D+1)=|G|+s(G).
\]
The cap makes it possible to pay for mergers. For example, two
directions of weight two becoming one of weight four decrease
$\uncap$ by only one, whereas $\cost$ decreases by two. We shall
remove the cap when passing back from a quotient to the original list.

\begin{lemma}[Potential increment]\label{lem:increment}
If the direction weights of $G$ are at most two, then for every
subspace $U$,
\begin{equation}\label{eq:increment}
 \cost(G)-\cost(G/U)\ge F_G(U)+\inG(U).
\end{equation}
\end{lemma}

\begin{proof}
Each inside direction of weight $b$ contributes $b+1$ on both sides.
For $j$ directions of weights $b_1,\ldots,b_j$ merging into a nonzero
direction, set $n=\sum b_i$ and $b_*=\max b_i$. The required inequality
is
\[
 n+j-\min\{n+1,4\}\ge n-b_*.
\]
There is equality for $j=1$ and for two singles. Otherwise
$j+b_*\ge4$. In particular, equality in a merging class requires
$n\le4$, since $n>4$ would force $j+b_*\ge5$.
\end{proof}

\begin{lemma}\label{lem:charges}
Let $G$ span a space of dimension $k\ge1$. Suppose that in every
nonzero quotient, including the space itself, the full projected list
has a kernel through degree $d$. Then
\begin{equation}\label{eq:charges}
 \cost(G)\ge\rho k,\qquad \uncap(G)\ge\rho k+\gamma.
\end{equation}
If all weights are at most two, the first bound also holds with
$\rho k+\gamma$ on the right.
\end{lemma}

\begin{proof}
Induct on $k$, using $\cost(\varnothing)=0$ in dimension zero.
In dimension one the weight is at least $p-d\ge3$, so
$\cost(G)=4$ and $\uncap(G)\ge p-d+1=\rho+\gamma$.
For $k>1$, if a line has weight $b\ge3$, project along it.
The decreases in $\cost$ and $\uncap$ are at least $4$ and $b+1$,
respectively, since mergers cannot increase either sum. Induction
applies to the quotient and $\rho\le4$.

Otherwise take a minimal sublist $H$ having a kernel through degree
$d$ and apply \eqref{eq:budget} in its span. Since $F$ and the
inside direction count are nondecreasing on restoring labels,
Lemma~\ref{lem:increment} gives
\begin{equation}\label{eq:recursion}
 \uncap(G)=\cost(G)\ge\rho a+\gamma+\cost(G/U).
\end{equation}
Here $U$ has dimension $a\ge1$ and lies in the span of $H$.
The first bound in the quotient completes the induction.
\end{proof}

\begin{proof}[Proofs of Theorems~\ref{thm:main} and~\ref{thm:five}]
Suppose a product vanishes and take a minimal vanishing sublist $E$
of rank $r$. Under either $2$-sparsity or the density hypothesis
of Theorem~\ref{thm:five}(i) the weights are at most two. Applying
Lemma~\ref{lem:charges} in the span with $d=0$ gives
\[
 2|E|\ge\cost(E)\ge\rho r+\sigma.
\]
This contradicts $|E|\le2r$ for $p\ge7$, or $3|E|<5r+4$ for $p=5$.
Under Theorem~\ref{thm:five}(ii), \eqref{eq:proj} gives
$F_E(U)\ge2a+3+q-h\ge2a+3$, also impossible. Apply the interpolation
argument of Corollary~\ref{cor:matrix} for the affine assertion.
\end{proof}

By Lemma~\ref{lem:split}, the tests can also be applied separately
to an inside list and its full projected outside list.

\section{The density bound and its equality case}\label{sec:edge}

The second sum in Lemma~\ref{lem:charges} is needed only once.
At the first projection we can afford to count every label in the
quotient, together with one more unit for each direction. This
recovers the constant $\gamma$ a second time.

\begin{proposition}\label{prop:graded}
If $E$ is minimal with a kernel through degree $d$ and has rank $r$,
then
\begin{equation}\label{eq:gradedbound}
 |E|+d\ge \tfrac12\rho r+\sigma .
\end{equation}
In particular multiplication by $P_E$ for any list $E$ is injective
through degree $d$ if $f_E(W)+d<\tfrac12\rho\dim W+\sigma$ for all
nonzero $W$.
\end{proposition}

\begin{proof}
Work in the span. For $r=1$ we have $|E|+d\ge p>\rho/2+\sigma$.
Otherwise use \eqref{eq:multroot}. If $a=r$, \eqref{eq:proj} gives
$|E|+d\ge2r+p-2>\rho r/2+\sigma$. For $a<r$ put $G=E/U$.
Since $f_E(U)\ge\inE(U)$ and $B_E(U)\ge s(G)$, we have
\begin{align}
 2|E|
 &=F_E(U)+f_E(U)+|G|+B_E(U)\notag\\
 &\ge F_E(U)+\inE(U)+\uncap(G)\notag\\
 &\ge (\rho a+\gamma)+\bigl(\rho(r-a)+\gamma\bigr).
 \label{eq:twice}
\end{align}
The last line uses \eqref{eq:budget} and Lemma~\ref{lem:charges}.
In equality, $E$ is simple, since every inside direction has weight
one and every outside maximum is one. The final assertion follows by
taking a minimal sublist in the event of failure.
\end{proof}

For $p\ge7$ the strict criterion of Proposition~\ref{prop:graded}
also follows from \cite[Corollary~4.3 and Proposition~10.1]{J}.
At $p=5$ it permits multipliers through degree two. For equality
there are two possibilities, according as the constant $\gamma$
in \eqref{eq:twice} is positive or zero.

\subsection{Equality in a quotient}

Call a full projection of rank $k$ \emph{tight} if its cost is
$\rho k$. Two observations will be useful. Projecting a tight list
along a direction of weight at least three costs exactly four and
leaves a tight list, since the cost in every quotient is at least
$\rho$ times its rank. Thus $\rho=4$, and no other directions merge.
Also, a tight list with weights at most two requires $\gamma=0$ by
Lemma~\ref{lem:charges}. Throughout this argument the hypotheses of that lemma are in force.

\begin{lemma}\label{lem:strict}
Under the hypotheses of Lemma~\ref{lem:charges} suppose $k>1$ and
$\uncap(G)=\rho k+\gamma$. Then $\gamma=0$, and some hyperplane
leaves exactly three labels of $G$ outside it.
\end{lemma}

\begin{proof}
If $\gamma>0$, we first rule out any weight $b\ge3$. Equality in
the induction for $\uncap$ would require $b+1=\rho=4$, no mergers
and equality in rank $k-1$. We argue by
induction on $k$ for the assertion when $\gamma>0$.
For $k>2$ equality in rank $k-1$ is excluded by induction. For $k=2$
there could be only one other direction, and projecting along it would
leave three labels on a line, fewer than $p-d=3+\gamma$.

If $\gamma=0$, then $\rho=4$ and $\cost(G)=\uncap(G)=4k$.
If every direction has weight at least three, we have a basis with
weight three on each direction and the assertion follows. Otherwise
pass to a tight projection of smallest positive rank with all weights
at most two. Such a projection exists by stripping off the heavy
directions as above. Its rank is at least two by the line bound. A hyperplane lifts to one with
the same number of outside labels. Keep the notation $G,k$ for this
projection. Every tight projection of smaller positive rank now has
only weights at least three, since lighter directions would survive
the removal of all heavier ones.

We have reduced both cases to weights at most two and
$\cost(G)=\rho k+\gamma$. Choose a minimal sublist $H$ as in
\eqref{eq:recursion}. We will need the freedom of pivot choice in
Section~\ref{subsec:pivot}. Whenever the current list is simple,
choose a pivot of weight two if one is available. For the resulting
space $U$ of dimension $a$, equality holds throughout
\[
 \rho a+\gamma\ge\cost(G)-\cost(G/U)
 \ge F_G(U)+\inG(U)
 \ge F_H(U)+s_{\mathrm{in},H}(U)\ge\rho a+\gamma .
\]
Thus $G/U$ is tight, $a=1+3q$, $h=q$, and there are $a+q$
directions inside $U$. The inside lists of $H$ and $G$ agree, since
adding any inside label strictly increases $F$.

Put $j=k-a$. If $j>0$, all weights of $G/U$ are at least three.
For $\gamma=0$ this follows from our choice of projection. For
$\gamma>0$ a lighter direction would again survive stripping, leaving
a tight list of positive rank with weights at most two. Hence
$\rho=4$ and the $j$ directions form a basis, each of weight at least
$p-d=3+\gamma$ by projection to a line. A weight of three gives the
desired conclusion. Otherwise all weigh four by equality in
Lemma~\ref{lem:increment}. Each comes from a pair of doubles, meaning
two directions of weight two, the only merger to weight four with
equality. Both retain their full weight in $H$, as the contribution
to $F$ is the smaller weight of the pair.

Thus $H=G$, also when $j=0$. If $b$ inside directions have weight two,
the cost drop is $2(a+q)+b+2j$, giving
\begin{equation}\label{eq:doubles}
 b+2j=(\rho-2)a+\gamma-2q .
\end{equation}
We claim $q=0$. Suppose $q>0$, and let $T$ be the space already
contracted just before the first shifted contraction, including the
root. Equality in the rank count $a\le1+2q+h$ and $h=q$ leave all
$q$ units of cochain degree for the $q$ shifts. Only exterior
contractions can precede the first shift, so $t=\dim T\le1+q$.

Equality in \eqref{eq:multroot} leaves exactly $B_G(U)+h$ units of
polynomial degree. Each of the $j$ final pairs needs a paid deletion
of weight two, and each shift costs at least one. Consequently no
inside direction is deleted at a cost, no pair pays twice, and the
pivot of the first shift has weight one. By our pivot choice no
weight two is then present. All $b$ inside doubles must already lie
in $T$, since a free deletion of a double leaves another double in
its class. Each outside pair must already have merged modulo $T$,
since otherwise its members would need separate paid deletions.
As $T$ is spanned by labels, this gives
\[
 \rho t+\gamma\ge\cost(G)-\cost(G/T)\ge2t+b+2j .
\]
With \eqref{eq:doubles} we get $(\rho-2)(a-t)\le2q$, impossible
because $a-t\ge2q$ and $\rho>3$.

Now $a=1$. Since $k>1$ we have $j>0$, $\rho=4$ and
$0\le\gamma\le1$. Thus $b+2j=2+\gamma$ with $b\le1$, giving
$j=1$. If $\gamma=0$, the rank-two list has weights $1,2,2$ and
the line of either double leaves three labels outside. If $\gamma=1$,
all three weights are two and $d=p-4$. Rescale the product to
$x^2y^2(x-y)^2$. After removing $x^2y^2$, test multiplication by
$(x-y)^2$ modulo $x^{p-2},y^{p-2}$ from degree $p-4$ to $p-2$.
In monomial order the matrix has size $n=p-3$, diagonal $-2$ and
adjacent diagonals $1$. Its determinant is $(-1)^n(n+1)$ by expansion
along the first row, nonzero modulo $p$. A kernel element of smaller
degree could be multiplied by a power of $x$ up to degree $p-4$
without vanishing in $T(V)$.
This rules out the final case.
\end{proof}

\subsection{Pencils and forbidden values}

\begin{theorem}[The pencil obstruction]\label{thm:edge}
Use \eqref{eq:parameters} with $d<\sigma$. Suppose for every
nonzero $W\le V$ that
\begin{equation}\label{eq:edge}
 f_E(W)+d\le
 \begin{cases}
  2\dim W+p-3 & p\ge7,\\
  (5\dim W+8)/3 & p=5.
 \end{cases}
\end{equation}
Multiplication by $P_E$ has a kernel through degree $d$ if and only
if $E$ contains $p+1-d$ distinct directions in a plane.
For prescribed $c_\ell$, the set of $x\in V^*$ satisfying
$\ell(x)+c_\ell\ne0$ for all labels fails to determine polynomials
of total degree at most $d$ if and only if such directions occur with
their forbidden affine hyperplanes meeting at a common point.
\end{theorem}

\begin{proof}
The $d$ missing factors of \eqref{eq:pencil} give a multiplier.
Conversely a minimal sublist $E_0$ with a kernel must attain equality
in \eqref{eq:gradedbound}. In \eqref{eq:twice}, Lemma~\ref{lem:strict}
forces the quotient to have dimension one. Its weight is $p-d$,
since $\uncap(G)=\rho+\gamma=p+1-d$. By \eqref{eq:slack}
and simplicity,
\[
 a=1+3q,\qquad |E_0|=a+q+p-d,\qquad
 |E_0|=\tfrac12\rho(a+1)+\sigma-d .
\]
Subtracting $p+1-d$ gives $4q=(3\rho/2)q$. Since $3\rho/2$ is
$5$ or $6$, we have $q=0$, as required.

If evaluation fails to be injective, multiply a nonzero vanishing
polynomial by the affine factors. Its top part gives a kernel element
by the reduction in Corollary~\ref{cor:matrix}. Let $W$ be the plane
just found. It has exactly $p+1-d$ labels by \eqref{eq:edge}.
Projection modulo $W$ leaves at most $\rho t/2$ labels in each
$t$-space by subtraction. Since $\gamma>0$, Proposition~\ref{prop:graded}
and the same reduction give injectivity through degree $d$ for any
offsets on the projected list.

Split $V^*$ into coordinates on $W$ and the remaining variables.
At every allowed point of $W^*$ our polynomial in the remaining variables
is therefore identically zero. Any nonzero coefficient gives a nonzero
polynomial on $W^*$ of degree at most $d$ vanishing off the forbidden
lines. Multiply it by the $p+1-d$ affine factors there and choose two
of the lines as coordinate axes. Dividing by $xy$ gives a nonzero
polynomial of degree at most $p-1$ vanishing on $(\F_p^\times)^2$.
Reduction on this grid writes it as
$A(x^{p-1}-1)+B(y^{p-1}-1)$ for scalars $A,B$. There is at least
one more forbidden line $y=\lambda x+\mu$, with $\lambda\ne0$.
Substitution gives the zero polynomial, since its equation is a factor.
The leading coefficient gives $A+B\lambda^{p-1}=A+B=0$.
The polynomial is therefore a multiple of $x^{p-1}-y^{p-1}$, so all
the lines pass through the origin.
Conversely, after translating a common point to the origin, the product
of the missing factors vanishes at every allowed point.
\end{proof}

For $d=0$ injectivity on constants is exactly the existence of an
allowed point. In particular, over $\F_p$ for $p\ge7$ one may add
$p-3$ arbitrary nonzero linear forms to a $2$-sparse list. Failure for
prescribed values occurs precisely when all the additional forms and
four original ones constitute a concurrent pencil. Four distinct
directions in a plane can indeed be completed to a pencil.
At five the density test \eqref{eq:edge} with $d=0$ applies to
$2$-sparse lists of rank at most eight, but a pair of bases of rank
nine already exceeds the bound.

\section{The first possible kernel for two bases}\label{sec:kernel}

For a $2$-sparse list and $p\ge7$, Proposition~\ref{prop:graded}
gives injectivity through degree $p-4$. Four distinct directions in
a plane give a kernel in degree $p-3$, by taking the missing factors
of \eqref{eq:pencil}. A multiplier need not split into linear factors.
There is a second example.

\begin{theorem}\label{thm:kernel}
Let $p\ge7$ be prime and $E$ a $2$-sparse list over $\F_p$. Multiplication by $P_E$ has a nonzero kernel
in degree $p-3$ if and only if $E$ contains, up to individual
rescaling, one of the following lists.
\begin{enumerate}
\item four distinct directions in a plane,
\item $x,y,z,x-y,x-z,y-z$ for independent $x,y,z$.
\end{enumerate}
\end{theorem}

The equality case of Lemma~\ref{lem:strict} reduces the problem to
a cubic polynomial in one variable.

\begin{proof}
For the second list, write $P=xyz(x-y)(x-z)(y-z)$. The determinant
\[
 D=\det\begin{pmatrix}
 x&x^2&x^p\\ y&y^2&y^p\\ z&z^2&z^p
 \end{pmatrix}
\]
is nonzero in the polynomial ring, since its six monomials are
distinct. Each factor of $P$ divides $D$, by a zero row or two equal
rows. Thus $D/P$ is a nonzero polynomial of degree $p-3$, and $D$
is zero in the truncated ring. This proves sufficiency.

Conversely, pass to a minimal sublist with a kernel through degree
$p-3$, again denoted by $E$, and work in its span. It is simple with $2r$ labels in rank $r\ge2$ by
Proposition~\ref{prop:graded}. Thus $\uncap(E)=4r$ and
Lemma~\ref{lem:strict} gives a hyperplane $W$ missing just three
labels. Write $A$ for the inside list.
After rescaling, the three outside labels are $z,z+u,z+v$ for
distinct nonzero $u,v\in W$. Choose a nonzero homogeneous $g$ of
degree $p-3$ killing the product. The vanishing identity lifts to
\[
 z(z+u)(z+v)P_Ag(z)=\alpha P_A z^p\qquad\text{in } T(W)[z].
\]
Indeed all powers below $p$ vanish, and $\alpha$ is the coefficient
of $z^{p-3}$ in $g$. It is nonzero since $P_Ag(z)\ne0$ by minimality and
the cubic is monic. Cancel $z$ and substitute $-u$ and $-v$. This gives
$P_Au^{p-1}=P_Av^{p-1}=0$.

Both directions must occur in $A$. For example, if $u$ is missing,
the projection along $u$ has at most $2t+2$ labels in any $t$-space
by sparsity. Its product is nonzero by Proposition~\ref{prop:graded},
so the coefficient of $u^{p-1}$ in $P_Au^{p-1}$ is nonzero.
If $u$ and $v$ are proportional, we have four directions in a plane.

Otherwise set $L=\spn{u,v}$. Divide $z^{p-1}$ by $(z+u)(z+v)$.
The coefficient of $z$ in the remainder is
\[
 -\frac{u^{p-1}-v^{p-1}}{u-v}
 =-\prod_{\lambda\in\F_p^\times\setminus\{1\}}(u-\lambda v).
\]
This polynomial identity follows by evaluating at $-u,-v$ before
truncation. Since the divisor is monic, the remainder commutes with
reduction to $T(W)$. The identity above thus forces $\alpha P_A$
times this remainder to be zero. If $L$ contains
four directions of $E$ we are done. Otherwise at most three labels
of $A$ lie in $L$. The outside part of $A$ projects modulo $L$ to
at most $2t+2$ labels in each $t$-space, since $L$ already contains
two. Its projected product is again nonzero. By Lemma~\ref{lem:split}
the displayed $p-2$ factors and the at most three inside labels have
zero product in $T(L)$. Their line weights are at most two, so
Theorem~\ref{thm:edge} forces a pencil. In particular $u-v$ occurs
up to scale. Taking $x=z$, $y=z+u$ and the third coordinate $z+v$
gives the second configuration.
\end{proof}

\section{The kernel and affine evaluation}\label{sec:evaluation}

Call each sublist in Theorem~\ref{thm:kernel} a \emph{configuration}
$C$. Write $d=p-3$. Attach to $C$ the homogeneous form $\Phi_C$ of
degree $d$ given by the missing factors in \eqref{eq:pencil}, or by
$D/P$ in the six-label case. Use coordinates and individual rescalings
as in that theorem. For constants $c=(c_\ell)_{\ell\in E}$ let
\[
 X_c=\{x\in V^*:\ell(x)+c_\ell\ne0\text{ for every }\ell\in E\}.
\]
Call $C$ \emph{concurrent} if some $t_C\in V^*$ satisfies
$\ell(t_C)=c_\ell$ on $C$, so its forbidden hyperplanes meet at
$-t_C$. In this case $\Phi_C(x+t_C)$ vanishes on $X_c$, since
both \eqref{eq:pencil} and $D$ vanish at field points.

\begin{theorem}\label{thm:basis}
Let $p\ge7$ be prime and $E$ be $2$-sparse. The forms $\Phi_C$,
one for each configuration, are a basis of the kernel of multiplication
by $P_E$ in degree $p-3$. For any offsets $c$, the polynomials
$\Phi_C(x+t_C)$, one for each concurrent configuration, are a basis
of the polynomials of total degree at most $p-3$ vanishing on $X_c$.
\end{theorem}

Projection can create configurations. To lift a kernel element from
a quotient we must know whether the new dependencies among the labels
also hold before projection. The terms of first degree in the forgotten
variables answer this question.

\subsection{A first-order condition}

The spans of the configurations in $E$ form a direct sum. Indeed each
contains twice its rank in labels and every nonempty proper sublist
contains strictly fewer than twice its rank. For the six edge forms
this follows since any two independent edges span at most three
edges. If two sublists attaining twice their ranks have spans meeting
in dimension $s$, sparsity on the sum forces at least $2s$ common
labels. Thus distinct configurations have disjoint labels, and applying
the same count to their successive unions proves the direct sum
assertion. Projecting away any such union leaves a $2$-sparse list,
by subtracting its size from the bound on preimages.

For scalars $b_\ell$ indexed by a list $A$, put
\[
 P'_A(b)=\sum_{\ell\in A} b_\ell P_{A\setminus\{\ell\}} .
\]
This is the coefficient of $t$ in $\prod_{\ell\in A}(\ell+t b_\ell)$.

\begin{lemma}\label{lem:linear}
Under the hypotheses of Theorem~\ref{thm:basis}, suppose
$g=\sum_C\lambda_C\Phi_C$ and
\begin{equation}\label{eq:tangent}
 hP_E+gP'_E(b)=0\quad\text{in }T(V),\qquad h\in T(V)_{d-1}.
\end{equation}
For each $\lambda_C\ne0$, the values $b_\ell$ on $C$ are the
values of a linear functional on its span.
\end{lemma}

\begin{proof}
First take a single configuration in its own span, with $g=\Phi_C$.
Use the normalized labels, scaling $b_\ell$ with $\ell$. For four
labels choose two as coordinates $x,y$. For six use $x,y,z$ as in
Theorem~\ref{thm:kernel}. We can arrange that the offsets of these
coordinates are zero. Indeed, choose a functional $t$ matching them
and subtract the directional derivative of $\Phi_C P_C$ along $t$
from \eqref{eq:tangent}. Differentiation preserves the ideal of
$p$th powers, so this just replaces $h$ by $h-\partial_t\Phi_C$
and $b_\ell$ by $b_\ell-\ell(t)$.

In the ordinary polynomial ring write $R$ for the resulting left
side. It belongs to the ideal of $p$th powers and is divisible by
the product of the coordinates, since none of them is omitted with
nonzero coefficient. For four labels $R=0$ since it has degree
$p$ and is divisible by $xy$. For six labels it has degree
$p+2$, so
\[
 R=xyz\bigl(\alpha x^{p-1}+\beta y^{p-1}+\gamma z^{p-1}\bigr).
\]
Each summand in \eqref{eq:tangent} retains at least two of
$x-y,x-z,y-z$. Hence $R$ and its first derivatives vanish at
$(1,1,1)$. Since $xyz$ is nonzero there, the same holds for the
parenthesis. Its gradient there is $-(\alpha,\beta,\gamma)$, so
again $R=0$.

Reducing this ordinary identity modulo any remaining label $\ell$
gives $b_\ell\Phi_C P_{C\setminus\{\ell\}}=0$ modulo $\ell$.
The missing factors in the plane are distinct from all four labels.
In the six-label case each difference occurs simply in $D$, since
setting $x=y$ in $\partial_xD$ leaves the term $-y^p z^2$, and
permuting the coordinates handles the other differences. Thus
$\ell$ does not divide $\Phi_C P_{C\setminus\{\ell\}}$ and all
normalized offsets vanish.

In general let $S$ be the union of the configurations with nonzero
coefficient and let $U$ be its span. We may take $S$ nonempty.
In $gP'_E(b)$ a term from $\Phi_C$ vanishes unless the omitted label
belongs to $C$. Thus its $U$-degree is at least $|S|+d-1$.
If the first nonzero $U$-degree of $h$ were less than $d-1$, its
product with $P_S\otimes P_{E/U}$ would survive by injectivity through
degree $d-1$ on both factors. This contradicts \eqref{eq:tangent}.
Taking $U$-degree $|S|+d-1$ therefore gives
$hP_S+gP'_S(b)=0$ in $T(U)$, after removing the nonzero tensor
factor $P_{E/U}$.

In the direct sum of the configuration spans, take degree $|C|+d-1$
on the chosen summand and degree $|C'|$ on each other summand $C'$.
Removing their nonzero products gives the single-configuration
identity with coefficient $\lambda_C$. Divide by it and apply the
first part.
\end{proof}

\subsection{Lifting and evaluation}

\begin{proof}[Proof of Theorem~\ref{thm:basis}]
The proposed homogeneous generators are independent by the direct
sum property. For a list consisting of one configuration the kernel
has dimension one. Indeed the configuration is minimal by
Theorem~\ref{thm:kernel}, and the coefficient $\alpha$ in its proof
is nonzero on every nonzero kernel element.

We prove generation by induction on rank, working in the span.
Extra variables cannot occur in a degree-$d$ kernel element since
every coefficient of positive degree in those variables would give
a kernel in smaller degree. If there is no configuration, apply
Theorem~\ref{thm:kernel}. Otherwise fix one, $C$, with span $W$.
Split $V=W\oplus L$ and write each outside label as $u_i+v_i$ with
$u_i\in W$ and $v_i\in L$. The list $G=(v_i)$ is $2$-sparse.

Take $g\in T(V)_d$ with $gP_E=0$. Write $g_0,g_1$ for the components
of $g$ in $W$-degrees zero and one. In the two lowest possible
$W$-degrees we obtain
\[
 g_0P_G=0,\qquad g_1P_G+g_0\sum_i u_i P_{G\setminus\{i\}}=0 .
\]
Here we used injectivity of multiplication by $P_C$ in degrees zero
and one. By induction $g_0$ is a sum of the asserted generators for
$G$. Apply any functional on $W$ to the second identity and use
Lemma~\ref{lem:linear}. On each configuration occurring in $g_0$,
every linear relation among the $v_i$ also holds among the $u_i$,
since it holds after applying every functional. The map
$v_i\mapsto u_i+v_i$ on that configuration therefore extends linearly
and is injective on its span. The configuration lifts to $E$.

Use the induced coordinates on each lift so that its generator projects
to the chosen generator. This only fixes a scalar by the one-dimensional
kernel calculation. Subtract these lifted terms from $g$, so $g_0=0$.
If $g$ is still nonzero its first $W$-degree must be $d$, since in
every intermediate degree both multiplication maps in the lowest
component argument are injective. Thus it belongs to the kernel for
$C$ itself. This completes the induction.

Finally let a nonzero polynomial $f$ of degree at most $d$ vanish
on $X_c$. Then $f\prod_{\ell\in E}(\ell+c_\ell)$ vanishes everywhere.
Reducing modulo $X_i^p-X_i$ lowers degrees by multiples of $p-1$.
Consequently the homogeneous parts of degrees $|E|+\deg f$ and
$|E|+\deg f-1$ vanish in $T(V)$.
By injectivity through degree $d-1$, $f$ must have degree $d$.
Its parts $g,h$ of degrees $d,d-1$ satisfy $gP_E=0$ and
\eqref{eq:tangent} with $b=c$. Homogeneous generation and
Lemma~\ref{lem:linear} show that only concurrent configurations occur
in $g$. Subtracting their translated polynomials leaves a polynomial
of lower degree vanishing on $X_c$, hence zero. Independence follows
from the highest parts.
\end{proof}

\subsection{Other finite fields}

There is one extra configuration in characteristic two. By a
\emph{Fano plane} we mean the seven nonzero binary combinations
of three independent forms, up to individual rescaling.

\begin{corollary}\label{cor:fields}
Over a field of order $Q\ge7$, truncate at the $Q$th powers.
Theorems~\ref{thm:edge}--\ref{thm:basis} hold with $Q$ in place
of $p$, with one amendment. For even $Q$ and $d=Q-4$, the two
criteria in Theorem~\ref{thm:edge} allow also a Fano plane, concurrent
in the evaluation criterion.
\end{corollary}

\begin{proof}
The $Q$th power map is linear over $\F_Q$, so all the arguments
apply, including the resolution with degree steps of $Q$. The
only exception is the determinant $(-1)^n(n+1)$ at the end of
Lemma~\ref{lem:strict}, which vanishes for even $Q$ at $d=Q-4$.
This case is not used in Theorems~\ref{thm:kernel}
and~\ref{thm:basis}, which need Lemma~\ref{lem:strict} only for
$\gamma=0$ and Theorem~\ref{thm:edge} only for $d=0$.

In the exceptional case the bound is $f_E(W)\le2\dim W+1$.
Take a minimal sublist $A$ with a kernel through degree $Q-4$.
By Proposition~\ref{prop:graded} it attains the bound in its span,
and its kernel first occurs in degree $Q-4$. No proper subspace
of its span can attain the bound, since projection would give a
$2$-sparse list with such a kernel. Thus for any label $v$ in $A$
the deletion $A-v$ is $2$-sparse. If $g$ is a nonzero homogeneous kernel element of degree $Q-4$,
$v g$ is a nonzero sum of the generators of Theorem~\ref{thm:basis}
for this deletion.

Up to scale the only linear factor of the six-label generator is $x+y+z$, and
it occurs simply. Indeed, substituting $z=ax+by$ into $D$ gives
\[
 (xy^Q-yx^Q)\bigl((a^2-a)x^2+(b^2-b)y^2\bigr)
\]
in characteristic two. For a factor $z-ax-by$, both $a,b$ must therefore be binary. Permuting the
variables covers every linear factor, and invertible binary changes
of coordinates preserve $D$ and take any such factor to $x$, which
occurs simply.

A sum with at least two active generators cannot have a linear factor.
By degree in the complementary variables, the factor lies in the sum
of the active spans. Call these summands blocks. Setting all but one
block to zero shows the factor has a nonzero component on each block.
Take its components as first coordinates. On the hyperplane where
the factor vanishes, eliminate the first coordinate of a second block.
Varying the remaining coordinates of the first block shows its
generator depends only on its first coordinate, as a polynomial.
This would make it a pure power, impossible for either generator.
Hence $v g$ comes from just one configuration. Adding $v$ gives
five directions in a plane or a Fano plane. Conversely the missing
factors or $D$ divided by the seven factors give the required kernel.

For affine evaluation, the span of either configuration attains the
bound, so the projected outside list is $2$-sparse. The restriction
argument in Theorem~\ref{thm:edge} reduces the question to that span.
For a Fano plane the top part of a vanishing polynomial there is a
multiple of $D$ divided by the seven factors, by the same deletion
argument. For the next degree use the proof of
Lemma~\ref{lem:linear} with the seven labels. After normalizing the
coordinate offsets, $R$ still has degree $Q+2$, is divisible by
$xyz$, and vanishes to order at least two at $(1,1,1)$.
Thus $R=0$ and simplicity of all seven factors forces concurrency.
Conversely a concurrent copy supplies a translated vanishing
polynomial, since $D$ vanishes on field points.
\end{proof}

\paragraph{Verification.}
The \href{https://github.com/zxcipo753/alon-jaeger-tarsi-f7-independent-face-cohomology/tree/3fdc5c9445b754c335da6ae91cc9be8dd455ae05/lean}{Lean~4 development} proves Theorems~\ref{thm:main}
and~\ref{thm:five} and Corollary~\ref{cor:matrix} in their full
stated ranges. It proves Lemmas~\ref{lem:split} and~\ref{lem:root},
including generation of $U$ by its labels, and the scaled potential
form of Lemma~\ref{lem:increment}. The additional equality analysis, the multiplier argument,
Lemma~\ref{lem:charges} and Sections~\ref{sec:edge}
through~\ref{sec:evaluation} are proved here on paper. The finite checks
test the face maps, the pivot alternatives, and examples of the kernels
and evaluation maps. No proof depends on them.

\paragraph{Author contributions and use of AI.}
Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, Lean~4 formalization, and manuscript drafting.

\end{document}